\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage{fancyhdr,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Sturmian factors and transient excesses in the exact one-axis delay sequence},pdfauthor={Luca Pezzullo},pdfkeywords={Sturmian factors, one-axis delay, Fibonacci numbers, discrepancy, curve periods}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\ph}{\varphi}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\clp}{\operatorname{clip}}
\newcommand{\rr}[1]{\sqrt{(#1)_+}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\LL}{\mathcal L}

\newcommand{\e}{\mathrm{e}}

\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries Sturmian factors and transient excesses\\[3pt]
in the exact one-axis delay sequence\par}
\vspace{10pt}
{\large Luca Pezzullo\par}
\vspace{4pt}
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{luca.pezzullo@unipd.it}\\[3pt]
December 31, 2026
\end{center}
\noindent\textit{Preface on the use of AI.}
This work was developed with extensive use of OpenAI ChatGPT, including GPT-6.3 Astra in the final development. The models contributed to the constructions, proofs, internal checks, literature search, computational tests, and preparation and revision of the manuscript.

\begin{abstract}
A threshold comparing Fibonacci numbers with weighted binomial coefficients gives the exact maximum finite one-axis substitution delay in K3 and LP. Its binary increment word has the recurrent factors of a Sturmian word of slope $c=\log_3\ph$, yet its global balance function grows logarithmically. We determine the last occurrence and count of blocks exceeding the upper Sturmian weight by at least $j$. For $s=\lceil cL\rceil-cL+j-1$, the last starting index is asymptotic to $H=L/(3^{2s}-1)$ whenever $H$ diverges, including moving levels and arbitrarily small positive $s$. Using the irrationality exponent theorem for curve periods, we obtain a counting error $O_\varepsilon(H^{1/2+\varepsilon})$ away from $s=0$ and $O_\varepsilon(L^{1/2+\varepsilon})$ at the first level, uniformly even as $s$ tends to zero. The first-level correction caused by crossings on the wrong side of the smooth transition is $O_\varepsilon(L^\varepsilon)$. We compute it to within $O(1)$ by comparing three intervals, characterize its possible unboundedness and construct different target growth rates for which the correction is at least quadratic along a subsequence.
\end{abstract}


\section{Introduction and results}
Let $F_0=0$, $F_1=1$, $F_{r+2}=F_{r+1}+F_r$. Set
\begin{equation}\label{threshold}
 b_t=\left\lfloor\frac{2(t+1)}{3}\right\rfloor,\quad
 W_t=(2^{b_t}-1)\binom{t}{b_t},\quad M_r=F_{r+1}-1,\quad
 \ell_r=\min\{t\ge1:W_t\ge M_r\}.
\end{equation}
For $r\ge50$, this integer is the exact maximum finite delay of one-axis substitution coverage in strong Kleene logic and the logic of paradox, with ordinary recalculation and a globally one-axis family, for either exact-value or designation observations \cite[Theorem~1.1]{P}. There $r$ is the size of the negative-clause core. Our results concern the integer sequence in \eqref{threshold} and require no further assumptions about the logical model.

Throughout, $r\ge50$ and $L,j\ge1$ are integers unless specified otherwise. Put
\[
 \ph=(1+\sqrt5)/2,\quad \nu=\log\ph,\quad \lambda=\log3,\quad
 c=\nu/\lambda,\quad \beta=1/(2\lambda).
\]
Logarithms are natural. We study the number of ones in a block of the increment word,
\[
 d_r=\ell_{r+1}-\ell_r,\quad S_{r,L}=\ell_{r+L}-\ell_r,\quad
 p=\lceil cL\rceil,\quad \delta=p-cL,\quad D_{r,L}=S_{r,L}-p .
\]
An upper mechanical word of slope $c$ has letters $\lceil z+(i+1)c\rceil-\lceil z+ic\rceil$ for a real intercept $z$. Its set of finite factors is denoted by $\LL_c$. Its two possible weights at length $L$ are $p-1,p$. We call $D_{r,L}>0$ an excess. The arithmetic exceptions in \cite[Theorem~1.2]{P} compare two different thresholds at a single index. No hypothesis about their occurrence is used here.

\begin{theorem}[Language and balance]\label{lang}
The word $d$ is binary and $D_{r,L}\ge-1$. Its recurrent language is $\LL_c$. For fixed $L$, each of the $L+1$ recurrent factors has frequency equal to the length of its coding interval, with error $O_L(1/\log N)$ up to index $N$. Moreover
\[
 \min_{r\ge50}S_{r,L}=p-1,\qquad
 \max_{r\ge50}S_{r,L}-\min_{r\ge50}S_{r,L}=\beta\log L+O(1).
\]
\end{theorem}

Write $T_j$ for the last $r$ with $D_{r,L}\ge j$ (zero for the empty set), $N_j$ for the number of such starts, and
\[
 s=s_j=\delta+j-1,\qquad H=R_j=\frac L{\exp(s/\beta)-1},\qquad R=R_1.
\]
We write $v_+=\max(v,0)$ and $\clp(v)=\min(1,v_+)$.

\begin{theorem}[Last starts and level counts]\label{levels}
Every $T_j$ is finite. As $L\to\infty$,
\begin{equation}\label{rates}
 T_1/R=1+O((\log L)^{-1/2}),\quad T_1\le R+O(R/L).
\end{equation}
These estimates hold along all lengths. For $s\ge s_0>0$ the following estimates are uniform as $H\to\infty$, including for varying $j$,
\begin{align}
 T_j&=H+O_{s_0}(H/\log H),\label{lastrate}\\
 N_j&=\beta L\log\frac{1-\exp(-(s+1)/\beta)}{1-\exp(-s/\beta)}
       +O_{s_0}(H/\log H).\label{count}
\end{align}
For every interval $I\subset(0,\infty)$ the corresponding count with $r/H\in I$ is
\begin{equation}\label{profile}
 H\int_I\clp(g_s(v))\,\dd v+O_{s_0}(H/\log H),\qquad
 g_s(v)=\beta\log(1+(\exp(s/\beta)-1)/v)-s .
\end{equation}
For $I\subset[a,b]$ with $0<a<b<\infty$ the error is $O_{a,b}(H/\log H)$ for all $s>0$.
\end{theorem}

At the first level the scale $R$ can greatly exceed $L$. We seek a counting error $o(L)$ even in that regime. Set
\begin{equation}\label{anomaly}
 P_L=\sum_{r\ge50}(D_{r,L})_+,\qquad
 C_L=\sum_{50\le r\le R}(-D_{r,L})_+ +\sum_{r\ge50,\ r>R}(D_{r,L})_+ .
\end{equation}
Thus $C_L$ counts the mass on the side opposite to the sign of the smooth excess. Put $g=\gcd(p,L)$, $p=ga$, $L=gq$, $\alpha=a/q$, and
\[
 X=\frac{\beta p}{\delta}=\frac{a}{2(a\lambda-q\nu)},\qquad K=\frac3{2\sqrt\pi}.
\]
Define, using nearest-integer rounding with ties settled downwards,
\begin{equation}\label{primitive}
 k=\operatorname{nint}\left(\frac{a}{2\nu}\log\frac{X}{5\e K^2}\right),
 \quad Z=\frac X2\log\frac{X}{5\e K^2\ph^{2k/a}},\qquad
 V=Z+\frac{19}{24}.
\end{equation}
These parameters depend only on $a/q$. For $v\in\mathbb R$ let
$B(v)=\sqrt{v_+}-\sqrt{(v-1/2)_+}$ and put
\[
 \mathcal A_L=\ind_{\{3\nmid p\}}\frac{4\sqrt X}{3a}B(V).
\]

\begin{theorem}[Critical correction]\label{critical}
Uniformly as $L\to\infty$,
\begin{align}
 P_L&=-\beta L\log(1-\exp(-\delta/\beta))+C_L+O(L/\log L),\label{pos}\\
 N_1&=\beta L\log\frac{1-\exp(-(\delta+1)/\beta)}
                             {1-\exp(-\delta/\beta)}
          +C_L+O(L/\log L),\label{one}\\
 C_L&=\mathcal A_L+O(g),\qquad
 C_L\ll 1+\frac{\min(1/\delta,\sqrt R)}q .\label{rootformula}
\end{align}
Since $q\gg\log L$, one may replace $C_L$ by $\mathcal A_L$ in both counting formulas with the stated errors. If $3\mid p$ then $C_L=O(1)$. For the other two residues Theorem~\ref{intervals} below gives an interval formula with absolute error $O(1)$.
\end{theorem}

The correction in \eqref{rootformula} is $o(L)$ if $\delta Lq^2\to\infty$. These estimates use elementary approximation bounds. The following stronger conclusion exploits the specific arithmetic of $c$.

\begin{theorem}[Uniform laws for the Fibonacci threshold]\label{sharp}
For every $\eps>0$, as $L\to\infty$,
\begin{align}
 C_L&=O_\eps(L^\eps),\label{smallC}\\
 N_1&=\beta L\log\frac{1-\exp(-(\delta+1)/\beta)}
                         {1-\exp(-\delta/\beta)}
               +O_\eps(L^{1/2+\eps}),\label{sharpN}\\
 P_L&=-\beta L\log(1-\exp(-\delta/\beta))
               +O_\eps(L^{1/2+\eps}),\label{sharpP}\\
 T_1/R&=1+O_\eps(L^{-1/3+\eps}).\label{sharpT}
\end{align}
For $s\ge s_0>0$ the errors in \eqref{lastrate}--\eqref{profile} improve to $O_{s_0,\eps}(H^{1/2+\eps})$. The same improvement, with constants depending on the compact interval and $\eps$, holds for the local version of \eqref{profile} at all $s>0$. There is an absolute constant $K_0$ such that at most $O_\eps(N^\eps)$ lengths $L\le N$ have $C_L>K_0$.
\end{theorem}

The external input in Theorem~\ref{sharp} is the irrationality exponent theorem of OpenAI \cite{OAI}. We give the field-membership argument and the quantitative deductions in Section~\ref{periods}. Theorems~\ref{lang}--\ref{critical} and the interval analysis use only elementary approximation estimates. The finer question whether $\sup_L C_L$ is finite leads to a second phase condition in Proposition~\ref{criterion}.

\paragraph{Related work.}
Mechanical codings, balance and the interval description of Sturmian frequencies are classical \cite[Ch.~2]{Lothaire}, \cite{Berthe}. Konieczny and M\"ullner \cite{KM} study subword complexity and M\"obius orthogonality for bracket words sampled along Hardy field sequences. The logarithmically perturbed rotation $\alpha n+\beta\log n$ has its own distribution theory, including work of Tichy and Turnwald \cite{TT} and Ohkubo \cite{Oh}. In particular, Yesha \cite[\S1.2, p.~3]{Yesha} explicitly inverts the difference of this phase at lag $h$. With $h=L$, slope $c$ and target $p+j-1$, his root is precisely $R_j$. His Theorem~1.1 concerns pair correlation modulo one, summed over lags for the smooth phase. We use this inversion as a starting point. Our questions concern the last individual crossing at each fixed lag, the number surviving integer rounding, and the change in this count caused by the periodic dependence of the exact rank on $t\bmod3$. Section~\ref{counter} shows why a general argument discarding that dependence would fail.

\section{The phase of the exact threshold}
Put $f(t)=\lambda t-\tfrac12\log t+\log K$ and define $x(r)>1$ by
\[
 f(x(r))=(r+1)\nu-\tfrac12\log5.
\]
The right-hand side is above $f(1)$ for $r\ge50$, and $f$ is increasing there. Interpolate $\log W_t$ linearly between consecutive integers $t\ge1$, obtaining a function $U$. Write $y_r=U^{-1}(\log M_r)$.

\begin{lemma}\label{phase}
We have $\ell_r=\lceil y_r\rceil$ and, with $b'_0=b'_1=7/24$, $b'_2=19/24$,
\begin{align}
 \log W_t&=f(t)-b'_{t\bmod3}/t+O(t^{-2}),\label{rank}\\
 y_r&=x(r)+O(1/r)=cr+\beta\log r+C+O(\log r/r),\label{asy}\\
 x'(r)-c&=\frac{c\beta}{x(r)-\beta}
         =\frac{\beta}{r}+O(\log r/r^2),\label{der}
\end{align}
where $C=c+(\frac12\log c-\log K-\frac12\log5)/\lambda$. In particular, for $r\ge1000$,
\begin{equation}\label{cap}
 S_{r,L}\le p \quad\text{if}\quad r\delta>11L/20+40 .
\end{equation}
\end{lemma}
\begin{proof}
For $w_t=2^{b_t}\binom t{b_t}$, the three successive ratios $w_{t+1}/w_t$ at $t=3m,3m+1,3m+2$ are
\[
 3-\frac1{2m+1},\quad 3-\frac1{m+1},\quad 3.
\]
The factor $1-2^{-b_t}$ is nondecreasing. Thus $W_{t+1}\ge2W_t$ for $t\ge1$, giving the inverse and the ceiling convention. By Robbins' bounds \cite{Robbins}, for $t=3m+i$, $0\le i\le2$, $m\ge1$,
\begin{align*}
 \log w_t-f(t)
 &=u_{3m}-u_{2m}-u_m+
 \sum_{h=1}^i\log\frac{2(3m+h)}{3(2m+h)}
     +\frac12\log(1+i/(3m)),\\
 &\hspace{15mm}\frac1{12n+1}<u_n<\frac1{12n}.
\end{align*}
The right side equals $(-7/72-i(i-1)/12)/m+O(m^{-2})$.
Adding $\log(1-2^{-b_t})$ gives \eqref{rank}. The interpolation error of $f$ is $O(t^{-2})$ since $f''(t)=1/(2t^2)$. Binet's formula gives $\log M_r=f(x(r))+O(\ph^{-r})$. Inverting first to order $O(1/r)$ and substituting $\log x(r)=\log(cr)+O(\log r/r)$ gives \eqref{asy}. Differentiating gives \eqref{der}.

For explicit bounds, $7/16<c<11/25$ follows by comparing $\ph^{16},\ph^{25}$ with $3^7,3^{11}$ respectively. For $r\ge1000$, $M_r\ge\ph^{r-1}$ by Binet, and $W_t\le3^t$ by the binomial theorem. Hence $\ell_r-1>2r/5$. Also $x(r)>2r/5$ by substitution. For $t\ge400$ the displayed remainder for $w_t$ has modulus at most
$(1/36+1/24+1/12+3/6+2/6)/m<4/t$,
using $|\log(2(3m+h)/(3(2m+h)))|\le h/(6m)$.
The deletion term has modulus below $1/t$. Interpolation therefore gives $|U(y_r)-f(y_r)|\le 5/(\ell_r-1)+1/(16(\ell_r-1)^2)$. Binet's error is less than $1/r$ here. Since $f'>1$ above 400, $|y_r-x(r)|<20/r$. Finally \eqref{der} gives $0<x'(r)-c<11/(20r)$ from $x(r)>2r/5$ and $f'(x)>1$. Integrate and apply the ceiling inequality to obtain \eqref{cap}.
\end{proof}

Define the surplus at level $j$ and its smooth model by
\[
 E_j(r)=y_{r+L}-y_r-(p+j-1),\qquad G_s(r)=\beta\log(1+L/r)-s.
\]
Thus $G_s(r)=g_s(r/H)$. By \eqref{asy} and \eqref{der}, uniformly in $L,j$,
\begin{equation}\label{drift}
 E_j-G_s=O(\log r/r),\qquad
 E_j-G_s=O(L\log r/r^2+1/r).
\end{equation}
The first estimate uses the two endpoints, the second integrates the derivative. Also $x(r)-\beta\ge cr$ eventually, so $E_j\le G_s+O(1/r)$. If $\sigma(z)=\lceil z\rceil-z$, then
\begin{equation}\label{ceiling}
 D_{r,L}\ge j\ \Longleftrightarrow\ E_j(r)>\sigma(y_r),\qquad
 D_{r,L}-j+1=E_j(r)+\sigma(y_{r+L})-\sigma(y_r).
\end{equation}
Equality in the first test is excluded, also when $y_r$ is an integer.

\section{Rotation estimates and factors}
Let $\|v\|$ denote distance to $\Z$. Conjugating $\ph$ proves that $c$ is irrational. For every $h\ge1$,
\begin{equation}\label{norm}
 \|hc\|>1/(6\ph^{2h}).
\end{equation}
Indeed, for the nearest integer $m$ the algebraic integer $\ph^h-3^m$ has nonzero integral norm. The absolute values of its two conjugate factors are bounded by $\sqrt3\lambda\ph^h\|hc\|$ and $(1+\sqrt3)\ph^h$, respectively.

\begin{lemma}\label{grid}
For any interval of at most $A H$ consecutive indices $r\ge50$ and any circular arc, the discrepancy in the number of $y_r$ modulo one in that arc is $O_A(H/\log H)$, uniformly in the initial index. The sum of $\sigma(y_r)$ differs from half the number of indices by the same order. For $n\asymp H$, the first $Q$ successive phases from $n$ have covering radius $O(1/Q+Q/H)$ whenever $Q\le\sqrt H$ is a convergent denominator of $c$.
\end{lemma}
\begin{proof}
For the counting assertion choose the largest convergent denominator $Q\le\sqrt H$. The next denominator exceeds $\sqrt H$, hence \eqref{norm} gives $Q\gg\log H$. In each full block of $Q$ indices starting at $n$, replace the phase by $x(n)+ic$ for $0\le i<Q$. The error is $O((Q+1)/n)$ by \eqref{der}. Replacing $c$ by its convergent then costs at most $1/Q$ and gives a translated regular grid. The arc-count error on this block is $O(1+Q^2/n)$, also valid when the error bound is large. For the first block use the trivial $O(Q)$ if $n<Q$. Summing over the other blocks and allowing a final remainder gives $O_A(H/Q+Q\log H+Q)$. Integrating the discrepancies for $\{\sigma>v\}$ over $0<v<1$ proves the second claim. The same grid comparison for one block proves the covering assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lang}]
We have $M_{r+1}<2M_r$ and $W_{t+1}\ge2W_t$, so $d_r$ is binary. For $t\ge6$, $W_{t+1}\le3W_t$. In the first two ratios in the proof of Lemma~\ref{phase}, the extra multipliers are $1+1/(2(4^m-1))$ and $1+1/(2(2\cdot4^m-1))$. The required inequalities reduce to $4^m\ge3m+2$ and $4\cdot4^m\ge3m+4$ for $m\ge2$. The third multiplier is one. Binet gives $M_{r+1}>\ph M_r$ for $r\ge50$. Thus for $k=\lfloor cL\rfloor$ and $t=\ell_r-1\ge6$,
\[
 W_{t+k}\le3^k W_t<\ph^L M_r<M_{r+L}.
\]
This proves the lower weight bound. For fixed $L$, \eqref{cap} eventually supplies every upper bound for every subblock. To see that these bounds characterize the language, put $u_i=\ell_{r+i}-\ell_r-ic$ for $0\le i\le L$. All the prescribed subblock bounds hold precisely when $\max u_i-\min u_i<1$. This is equivalent to a common point of the intervals $(u_i-1,u_i]$, which is a mechanical intercept.

The $L+1$ cuts $-ic\bmod1$ partition the circle. Distinct open arcs give distinct factors, since each nonconstant prefix sum increases by one at its own cut in $(0,1)$. Endpoints give adjacent factors. By \eqref{der}, $y_{r+i}=y_r+ic+O_L(1/r)$. Discarding $r\le\sqrt N$ and applying Lemma~\ref{grid} to the arcs and to $O_L(N^{-1/2})$ neighborhoods of the cuts proves the frequency statement. This gives the minimum weight. Finally $S_{r,L}=cL+\beta\log(1+L/r)+O(1)$ uniformly, with the largest logarithmic term attained at $r=50$, proving the balance assertion.
\end{proof}

\section{Counts and last starts}\label{counts}
\subsection{The profile and its integral}
On $a_0 H\le r\le b_0 H$ for fixed $0<a_0<b_0$, the first bound of \eqref{drift} gives $|E_j(r)-g_s(r/H)|\le \rho$ with $\rho=O_{a_0,b_0}(\log H/H)$. Split any subinterval at the four values $-\rho,\rho,1-\rho,1+\rho$ of the decreasing function $g_s$. Below $-\rho$ and above $1+\rho$ the indicator in \eqref{ceiling} is constant. Where $|g_s|\le\rho$ it can equal one only if $\sigma(y_r)\le2\rho$. Where $|g_s-1|\le\rho$ it can vanish only if $\sigma(y_r)\ge1-2\rho$. Lemma~\ref{grid} bounds the errors on these two pieces by $O_{a_0,b_0}(H/\log H)$. In the interior $0<E_j<1$ and the integer $D_{r,L}-j+1$ equals the indicator. Sum the second identity of \eqref{ceiling}, applying Lemma~\ref{grid} to both the original and the translated interval. This gives the same error there, including the $O(H\rho)$ cost of replacing $E_j$ by $g_s$. The sum of the clipped profile differs from its integral in index units by $O(1)$ by monotonicity. This proves the compact-interval estimate for all $s>0$.

For $s\ge s_0$, put $U_s=\exp(s/\beta)-1\ge U_{s_0}>0$. The identity
\[
 g_s(v)=\beta\log\frac{v+U_s}{v(1+U_s)}
\]
shows that $g_s(v)\to+\infty$ as $v\downarrow0$ uniformly, and $g_s(v)$ is uniformly negative for $v\ge2$. The error $E_j-G_s$ is bounded even at the initial indices. Thus all starts below $a_0 H$ qualify for a sufficiently small fixed $a_0=a_0(s_0)$, and none above $2H$ qualify once $H$ is large. The clipped function has the same constant values there. This proves \eqref{profile} on arbitrary intervals. Integrating the level sets of the clipped function gives
\[
 H\int_0^\infty\clp(g_s(v))\,\dd v
 =L\int_0^1\frac{\dd w}{\exp((s+w)/\beta)-1}
 =\beta L\log\frac{1-\exp(-(s+1)/\beta)}{1-\exp(-s/\beta)}.
\]
This proves \eqref{count}. In particular, if $j\to\infty$ and $H\to\infty$, then
\begin{equation}\label{deep}
 N_j\sim(8\beta/9)H,\qquad
 N_{j+1}/N_j\longrightarrow1/9,\qquad T_{j+1}/T_j\longrightarrow1/9,
\end{equation}
where the last limit uses \eqref{lastrate} below. Indeed $R_{j+1}/R_j\to1/9$, so the next scale diverges too.

\subsection{Finding a crossing}
Finiteness follows from \eqref{cap}. For $s\ge s_0$, $|g_s'(v)|=\beta U_s/(v(v+U_s))$ is bounded below on $1/2\le v\le2$. Thus \eqref{drift} excludes starts above $H+O_{s_0}(\log H)$. Take the largest convergent denominator $Q\le\sqrt H$, hence $Q\gg\log H$. In a block of $Q$ indices starting at $\lceil H(1-A/\log H)\rceil$, $E_j$ is at least a constant times $A/\log H$ for large $H$. For fixed $A$ sufficiently large in terms of $s_0$, the covering estimate in Lemma~\ref{grid} gives a phase strictly below an integer within this distance. This proves \eqref{lastrate}.

For $j=1$ write $u=\exp(\delta/\beta)-1$. Convexity gives
\[
 2\lambda\delta\le u\le8\delta,\qquad R\ge L/8,\qquad R\delta\asymp L.
\]
On $r\ge R/2$ the second bound of \eqref{drift} gives
\begin{equation}\label{fine}
 E_1=G_\delta+O(\delta e_L),\qquad e_L=(\log R)/R+1/L .
\end{equation}
For $R/2\le r\le2R$, $-G_\delta'(r)\asymp\delta/R$. Since also $E_1\le G_\delta+O(1/r)$, there are no positive excesses above $R+A R/L$ for an absolute $A$ sufficiently large.

To get a lower bound uniform in tiny $\delta$, choose the largest convergent denominator $Q\le\sqrt R$ and put $\eps=A/\sqrt{\log L}$, now with $A$ a large fixed constant. Set
\[
 n=\lceil(1-\eps)R\rceil,\qquad m=\max(1,\lfloor\eps R/(4L)\rfloor).
\]
For $n\le r<n+Q$ and $0\le h<m$, all the starts $r+hL$ lie between $(1-\eps)R$ and $(1-\eps/2)R$ for large $L$. Since $e_L=o(\eps)$, each $E_1(r+hL)\gg\eps\delta$. Hence
\[
 y_{r+mL}-y_r-mp\gg m\eps\delta\gg\eps^2
\]
by $m\ge\eps R/(8L)$. The covering radius of the $Q$ initial phases is $O(1/\log R)$. Choose $A$ large enough that an open arc strictly below an integer, shorter than this total surplus and longer than twice the covering radius, is available. For a starting phase in the arc, $\ell_{r+mL}-\ell_r>mp$. One of the $m$ blocks has positive excess. This proves \eqref{rates} and completes Theorem~\ref{levels}.

\begin{corollary}[Depth of uniform locality]\label{locality}
Let $H_*(n)$ be the largest integer $h$ such that all blocks of lengths at most $h$ beginning at $r\ge n$ lie in $\LL_c$. With $\omega_+=\limsup_{L\to\infty}(-\log\delta)/\log L$,
\[
 \liminf_{n\to\infty}\frac{\log H_*(n)}{\log n}=\frac1{1+\omega_+},
\]
where the right side is zero for $\omega_+=\infty$.
\end{corollary}
\begin{proof}
The subblock criterion gives $H_*(n)=\min\{L:T_1(L)\ge n\}-1$, finite by \eqref{rates} and tending to infinity. Now $T_1(L)\asymp L/\delta$. If $\omega_+$ is finite, bounding $T_1(L)$ by $O_\eta(L^{1+\omega_++\eta})$ gives the lower bound on letting $\eta\downarrow0$. Taking $n=T_1(L)$ along a sequence realizing the limsup gives the other bound, including the infinite case.
\end{proof}

\section{The first-level transition}
\subsection{Signed sums and localization}
For $n\ge50$,
\begin{align}
 \sum_{r=50}^n D_{r,L}
 &=\sum_{i=1}^{L}\ell_{n+i}-\sum_{i=0}^{L-1}\ell_{50+i}-p(n-49)\notag\\
 &=\int_0^n G_\delta(r)\,\dd r+O(L/\log L).\label{signed}
\end{align}
Indeed, use \eqref{asy} at both ends. The sums of the phase errors are $O(\log^2 L)$ uniformly even for unbounded $n/L$. Rounding contributes two cancelling half-lengths with error $O(L/\log L)$ by Lemma~\ref{grid}. The smooth terms telescope back to $\sum_{r=50}^nG_\delta(r)$, whose integral error is $O(\log L)$ by monotonicity and integrability at zero. At $n=\lfloor R\rfloor$ the integral equals
\[
 \int_0^R G_\delta(r)\,\dd r+O(1)
 =\beta L\log(1+R/L)+O(1).
\]
Adding $C_L$ gives \eqref{pos} exactly up to the stated error.

To subtract the excess above level one, apply \eqref{signed} with $D-1$ and $G_{\delta+1}$ in place of $D$ and $G_\delta$ (the adjustment of the initial endpoint is $O(1)$). The latter function vanishes at $R_2\asymp L$. By \eqref{drift}, the signs of $E_2$ and $G_{\delta+1}$ agree outside an $O(\log L)$ neighborhood of $R_2$. Indeed on the comparable scale the absolute derivative is $\asymp 1/L$ near the zero, and the small and large ranges are treated as in Section~\ref{counts}. Therefore $D-1$ has the corresponding weak sign outside this neighborhood, and $|D-1|\le1$ inside it. Consequently
\[
 \sum_{r\ge50}(D_{r,L}-1)_+
 =-\beta L\log(1-\exp(-(\delta+1)/\beta))+O(L/\log L).
\]
Subtracting from \eqref{pos} gives \eqref{one}.

\begin{lemma}\label{strip}
Every contribution to $C_L$ is a unit and lies in
\[
 |r-R|\ll\log R+1/\delta .
\]
If $\delta>1/\log L$, then $C_L=O(1)$. If $\delta\le1/\log L$, all contributions lie in a single residue class of $r$ modulo $q$, and $C_L\ll1+1/(\delta q)$. In all cases $\log R\ll q$ and $q\gg\log L$.
\end{lemma}
\begin{proof}
All assertions refer to sufficiently large $L$. For $r\le a_0L$ with $a_0$ small, the bounded error in \eqref{asy} gives $D\ge0$. For $a_0L\le r\le R/2$,
\[
 G_\delta(r)\ge\beta\log\frac{1+L/r}{1+L/(2r)}\gg_{a_0}L/r ,
\]
which dominates the second error in \eqref{drift}. For $r\ge2R$ the upper estimate for $T_1$ applies. In the middle range \eqref{fine} and the derivative bound confine the possible wrong signs to the stated strip, where $E_1=o(1)$ and $D\in\{-1,0,1\}$. Each nonzero $D$ there forces $\dist(y_r,\Z)\le|E_1(r)|$ by the ceiling rule.
By \eqref{norm}, $\delta/g=a-qc\ge\|qc\|\gg\ph^{-2q}$. Hence $R\ll L/\delta\ll q\ph^{2q}$, proving both logarithmic bounds.

If $\delta>1/\log L$, the strip has length $O(\log L)$ and $\dist(x(r),\Z)=O(\log L/L)$ at contributing indices. Two such indices at distance $h$ give $\|hc\|\ll\log L/L$ by \eqref{der}, whence $h\gg\log L$ by \eqref{norm}. This proves boundedness.

For $\delta\le1/\log L$ the strip has length $O(1/\delta)$ and $\delta\log R=O(1)$. At a contributing index there is an integer $t$ with $|x(r)-t|\ll1/R$ by \eqref{fine} and \eqref{asy}. Put $\psi(r)=x(r)-\alpha r$. On the strip
\[
 \psi'(r)=O(\delta^2/L+\delta/L^2+\delta^2\log R/L^2).
\]
Indeed $\beta/R=\delta/L+O(\delta^2/L)$ and $|r-R|\ll1/\delta$. Thus
\[
 |t-\alpha r-\psi(R)|\ll\delta/L+1/L^2=o(1/L).
\]
The possible values $t-\alpha r$ belong to $q^{-1}\Z$. At most one occurs, and it fixes $r$ modulo $q$. Counting this progression proves the lemma.
\end{proof}

\subsection{Three intervals and a bounded error}\label{intervalsection}
Let $r_0$ be given by $x(r_0)=X$ and write $z_0=X-\alpha r_0$. This is the maximum of $\psi$, since $x'(r_0)=\alpha$ and $x''<0$. Substitution gives
\begin{equation}\label{z}
 z_0=\alpha+\frac{\alpha}{2\nu}\log\frac{X}{5\e K^2}.
\end{equation}
For $\delta\le1/\log L$, choose the integer
\[
 m=\begin{cases}
 \operatorname{nint}(qz_0),&\delta\le1/L,\\
 \operatorname{nint}(q\psi(R)),&1/L<\delta\le1/\log L.
 \end{cases}
\]
Set $\theta=(\nu/\alpha)(z_0-m/q)$, $T=\alpha R+m/q$, and $h(v)=v-1-\log v$ for $v>0$. For $i=0,1,2$ define
\begin{equation}\label{sets}
 I_i=\left\{t>0:\ \frac12 h\left(\frac{t+2b'_i}{X}\right)
                 <\theta+\frac{b'_i}{X}\right\},
 \qquad J_i=I_{i+p}-p ,
\end{equation}
with subscripts taken modulo three. Each $I_i$ is empty or an interval. Let $|A|$ denote length and set
\begin{equation}\label{intervalmass}
 \mathcal M=\sum_{i=0}^2\left(
 |(-\infty,T]\cap(I_i\setminus J_i)|
 +|(T,\infty)\cap(J_i\setminus I_i)|\right).
\end{equation}

\begin{theorem}[Interval formula]\label{intervals}
If $\delta\le1/\log L$ and $3\nmid p$, then
\[
 C_L=\frac{\mathcal M}{3a}+O(1).
\]
If $3\mid p$ or $\delta>1/\log L$, then $C_L=O(1)$. All constants are absolute.
\end{theorem}

\begin{proof}
By Lemma~\ref{strip} it suffices to treat the small-$\delta$ case. First, $X\asymp R$ and
\[
 |r_0-R|\ll L+\log R,\qquad
 |z_0-\psi(R)|\ll(\delta+\log R/R)^2.
\]
In fact $X=\beta cL/\delta+\beta$, $R=\beta L/\delta+O(L)$, and \eqref{asy} gives the first estimate. The second follows by Taylor expansion since $|x''(r)|\ll R^{-2}$ between these points, from \eqref{der}. Thus $\theta=o(1)$ and, if $\delta\le1/L$, $q|z_0-\psi(R)|=o(1)$ using $\log R\ll q\le L$. In both cases every contribution in Lemma~\ref{strip} must have
\begin{equation}\label{lattice}
 t=\alpha r+m/q\in\Z .
\end{equation}
For this forward implication the distance of $q(t-\alpha r)$ to the specified rounding argument tends to zero. A choice at an exact half-integer cannot discard a contributing point.

On this progression the integer $t$ has step $a$. The identity
\begin{equation}\label{identity}
 f(t)-((r+1)\nu-\tfrac12\log5)=\tfrac12 h(t/X)-\theta
\end{equation}
is exact. It follows either by subtraction at $X$ or from $\lambda-\nu/\alpha=1/(2X)$. By \eqref{rank}, for $t\equiv i\pmod3$ and $t\asymp X$, $r\asymp X$,
\begin{align}
 \log W_t-\log M_r
 &= B_i(t)+O(X^{-2}),\label{signmodel}\\
 B_i(t)&=\tfrac12h((t+2b'_i)/X)-\theta-b'_i/X .\notag
\end{align}
Indeed $f(t)-b'_i/t=\lambda t-\tfrac12\log(t+2b'_i)+\log K+O(t^{-2})$. The same formulas hold at $t+p,r+L$ with index $i+p$.

We justify using these comparisons on all relevant points. Actual contributions have $t/X=1+o(1)$ by the strip bound and \eqref{asy}. Every point of $I_i$ or $J_i$ has the same property by $h(v)\ge0$, with unique minimum at 1, $\theta=o(1)$ and $p/X=o(1)$. On this union, including actual contributions, $r\asymp X$ since $m/q=O(\log X)$, and $r\ge50$ for large $L$. Equation~\eqref{identity} at both endpoints shows that $x(r)-t=o(1)$ and $x(r+L)-(t+p)=o(1)$. Hence the two ceilings are either the indicated rank or one higher, and
\[
 D_{r,L}=\ind_{\{M_{r+L}>W_{t+p}\}}-\ind_{\{M_r>W_t\}}.
\]
All endpoint equalities are covered by these strict tests.

Replacing the last two indicators by $\ind_{J_i}(t)$ and $\ind_{I_i}(t)$ costs only $O(1)$ lattice points. Indeed a disagreement requires $|B_i(t)|\le A/X^2$ or its translate, and $B_i''(t)=1/(2(t+2b'_i)^2)\gg X^{-2}$ on $[X/2,2X]$. On each side of the minimum the preimage of this band has length $O(1)$, by integrating the lower bound on curvature from the endpoint closer to the minimum. This argument also covers an interval of zero length and a double root. Off the union both actual and modeled contributions vanish. For $3\nmid p$, $3\nmid a$, so each residue has spacing $3a$ on the progression. Counting a bounded number of intervals on each lattice gives $C_L=\mathcal M/(3a)+O(1)$.

If $3\mid p$ then $J_i=I_i-p$ and
\[
 B_i(t+p)-B_i(t)=\lambda\delta-\tfrac12\log(1+p/(t+2b'_i)).
\]
Its zero is $p/u-2b'_i$ with $u=\exp(\delta/\beta)-1$, and the difference is increasing. Wrong signs are confined between that zero and $T=p/u+m/q$, a distance $O(1+\log R)$. The lattice step is at least $a\asymp q\gg\log R$. This proves the remaining bound.
\end{proof}

\subsection{The square-root term and its arithmetic meaning}
Suppose $\delta\le1/L$ and $3\nmid p$. Removing the translations by $p$ in \eqref{intervalmass} changes total length by $O(p)$, since each translated interval has symmetric difference of length at most $2p$ with the original. On $t>0$ the expression $B_i(t)$ in \eqref{signmodel} decreases with $b'_i$, so
$I_0=I_1\subseteq I_2$. Translation by $p$ on the residue labels permutes the three labels cyclically. On the left of $T$, exactly one pair of labels contributes on $I_2\setminus I_0$. On the right exactly one pair contributes on the same set. Thus
\begin{equation}\label{simple}
 C_L=\frac{|I_2|-|I_0|}{3a}+O(g).
\end{equation}
This cancellation removes the location of the cut from the leading term.

Let $w(v)$ be the length of $\{z>0:h(z)<v\}$, zero for $v\le0$. Near zero,
\[
 w(v)=2\sqrt{2v_+}+e(v),\qquad |e'(v)|\ll \sqrt{v_+}.
\]
Indeed $z\mapsto(z-1)\sqrt{2h(z)/(z-1)^2}$ extends analytically at 1 with derivative one. The difference of its local inverse at $\pm\sqrt{2v}$ contains only odd powers. The residual starts in degree three, so the derivative bound also holds across zero. For our parameters $X\theta=Z$ by \eqref{z} and the choice of $m=a+k$. Since $\theta=o(1)$, the entire sublevel set in the scaled variable is near 1 when nonempty. The constraint $t>0$ does not truncate it. Thus
\[
 |I_i|=Xw(2\theta+2b'_i/X).
\]
The two arguments differ by $1/X$. Applying the derivative bound to their difference, rather than estimating two errors separately, gives
\[
 |I_2|-|I_0|
 =4\sqrt X\left(\rr{Z+19/24}-\rr{Z+7/24}\right)+O(1).
\]
This proves the first assertion of \eqref{rootformula} in the small range. Here $g=L/q\ll\sqrt R/q$, so the bound in \eqref{rootformula} follows from boundedness of $B$ and Lemma~\ref{strip}. For $\delta>1/L$ we have $\sqrt X/a\ll g$, and $C_L\ll1+1/(\delta q)\ll g$ by the lemma. Also $1/\delta\ll\sqrt R$ in this range. The case $3\mid p$ follows directly from Theorem~\ref{intervals}. This completes Theorem~\ref{critical}.

\subsection{A test for boundedness}
\begin{proposition}\label{criterion}
There is a uniform bound $C_{gq}\le C_q+O(1)$ whenever $p/L=a/q$ in lowest terms and $L=gq$. The sequence $(C_L)$ is unbounded if and only if there is a sequence of reduced upper convergents $a/q$ of $c$, $3\nmid a$, $q\to\infty$, for which, with $V$ from \eqref{primitive} and $\tau=q^2/X$,
\[
 V>0,\qquad \tau/V\longrightarrow0,\qquad \tau V\longrightarrow0.
\]
\end{proposition}
\begin{proof}
The numerator $a$ always equals $\lceil qc\rceil$ since $a-qc=\delta/g<1$. If the first bound failed we could take a sequence with $C_L-C_q\to\infty$. By Lemma~\ref{strip} and Theorem~\ref{intervals} we may assume $3\nmid p$, $\delta\le1/\log L$ and $\delta q\to0$. Then $q|z_0-\psi(R)|=o(1)$ by the estimate in the proof of Theorem~\ref{intervals}, since $\log R\ll q\le L$. There is a contributing point. The proof of Lemma~\ref{strip} now forces $m=\operatorname{nint}(qz_0)$. The intervals $I_i$ consequently depend only on $a/q$.

For $t$ to the left of $T$, except within $O(1+\log R)$ of it, the same-residue comparison at the end of the proof of Theorem~\ref{intervals} gives $B_{i+p}(t+p)\le B_{i+p}(t)$. Thus $I_i\setminus J_i$ there is contained in $I_i\setminus I_{i+p}$. On the right, outside the same band, the reverse inequality gives $J_i\setminus I_i\subseteq I_{i+p}\setminus I_i$. These inclusions are applied only for positive $t$, as all intervals lie near $X$. By nesting and cycling of the labels,
\[
 \mathcal M\le |I_2|-|I_0|+O(q).
\]
At the primitive length $q$, $\delta_q=a-qc=\delta/g<1/q$ eventually. Thus \eqref{simple} there uses exactly these intervals, and $C_L\le C_q+O(1)$, a contradiction.

For $3\nmid a$, \eqref{rootformula} at $L=q$ gives
\[
 C_q=\frac{4q}{3a\sqrt\tau}\,B(V)+O(1).
\]
Here $B$ vanishes for $V\le0$ and is comparable to $\min(\sqrt V,1/\sqrt V)$ for $V>0$. The stated conditions are equivalent to divergence of this main term along a subsequence. They imply $\tau\to0$ and hence $0<a/q-c=\beta\alpha/X=o(q^{-2})$. Legendre's criterion then gives upper convergents. The converse follows by taking $L=q$.
\end{proof}

\section{Curve periods and uniform estimates}\label{periods}
\begin{lemma}[Arithmetic input]\label{input}
For each $\eta>0$ we have $\|mc\|\gg_\eta m^{-1-\eta}$ for all positive integers $m$. Consecutive convergent denominators $Q,Q'$ of $c$ satisfy $Q'=Q^{1+o(1)}$.
\end{lemma}
\begin{proof}
We use the theorem \texttt{irrationality\_exponent} of OpenAI \cite{OAI}, with independent verification files described in \cite{Suth}. It assigns irrationality exponent two to every real irrational element of the field generated over $\overline{\mathbb Q}$ by the indicated iterated integrals on smooth affine curves with algebraic endpoints. For a positive algebraic number $b$, take the smooth affine curve $\mathbb G_m$ with coordinate ring $\overline{\mathbb Q}[T,T^{-1}]$. The one-form $T^{-1}\dd T$ and the path $t\mapsto1+t(b-1)$, $0\le t\le1$, give the real logarithm of $b$. This is a length-one integral, with no choice of complex logarithm needed. Taking $b=\ph$ and $b=3$ shows that their quotient of logarithms belongs to the field. The conjugation argument before \eqref{norm} proves irrationality.

By the definition of the exponent, for each $\eta>0$ only finitely many denominators $m$ can give $|c-h/m|<m^{-2-\eta}$ for an integer $h$. Absorbing the finitely many small denominators proves the first assertion. Now $\|Qc\|<1/Q'$ gives $Q'\ll_\eta Q^{1+\eta}$ for every $\eta>0$.
\end{proof}

For comparison, the earlier $3d/s$ bound in \cite[Theorem~12.1]{Ch} for $s$ matching embeddings in degree $d$ gives six here. The real parts of logarithms of the conjugate of $\ph$ equal $-\nu$, whereas those for 3 remain $\lambda$. Only the identity embedding matches. The argument above uses the later result for the whole field.

\begin{proof}[Proof of Theorem~\ref{sharp}]
The reduced approximation satisfies
\[
 \delta=g(a-qc)\gg_\eta gq^{-1-\eta}.
\]
Thus Lemma~\ref{strip} gives $C_L\ll_\eta1+q^\eta/g$, proving \eqref{smallC}. This deduction uses only localization and phase separation. The interval formula describes the correction on a finer scale.

Choose $K_0$ so that $C_L>K_0$ implies $\delta q<1$, using Lemma~\ref{strip} and absorbing finitely many initial cases. Then $0<a/q-c<1/q^2$. There are $O(1)$ reduced fractions of this kind per dyadic denominator block $Q\le q<2Q$, since they lie in an interval of length $1/Q^2$ and distinct ones are separated by at least $1/(4Q^2)$. Each has $g\ll_\eta q^\eta$ by the preceding inequality. Summing and taking $\eta<\eps$ proves the assertion on exceptional lengths.

In Lemma~\ref{grid}, the largest convergent denominator below or equal to $\sqrt H$ is now $H^{1/2+o(1)}$. Thus the bound $O_A(H/Q+Q\log H+Q)$ becomes $O_{A,\eps}(H^{1/2+\eps})$, and the covering radius is $O_\eps(H^{-1/2+\eps})$. The proof of \eqref{profile} carries through with the improved error, since the drift costs only $O(\log H)$ on the comparable scale. For \eqref{lastrate}, start the block of $Q$ indices at $\lceil H-H^{1/2+\eps}\rceil$ for $0<\eps<1/2$. The surplus $\gg_{s_0}H^{-1/2+\eps}$ dominates the covering radius by using $\eps/2$ in that estimate. In \eqref{signed} the two endpoint sums accordingly cost $O_\eps(L^{1/2+\eps})$. All the other errors in the proofs of \eqref{pos} and \eqref{one} are $O(\log^2 L)$ or $C_L$. This proves \eqref{sharpN} and \eqref{sharpP}.

For \eqref{sharpT} we have $L/8\le R\ll_\eta L^{2+\eta}$. In the concatenation proof use a relative width $w=L^{-1/3+\eps}$ with $0<\eps<1/3$, in place of its $\eps$. We have $e_L=o(w)$ and $Q=o(wR)$. The margin is now $\gg w\max(\delta,w)$. If $\delta\ge L^{-1/3}$ then $w\delta\sqrt R\gg w\sqrt{L\delta}\gg L^\eps$. Otherwise $w^2\sqrt R\gg L^{2\eps}$. Either bound dominates $R^{o(1)}$. The margin therefore exceeds twice the covering radius, giving the lower bound. The upper bound follows from \eqref{rates}.
\end{proof}

\begin{corollary}\label{full}
The length of uniform Sturmian locality satisfies $H_*(n)=n^{1/2+o(1)}$.
\end{corollary}
\begin{proof}
The bound $T_1(L)\ll_\eta L^{2+\eta}$ gives the lower exponent by Corollary~\ref{locality}. For an upper convergent $a/q$, $0<a-qc<1/q$, hence $T_1(q)\gg q^2$. Take the first upper convergent denominator at least $A\sqrt n$ for a sufficiently large constant $A$. Upper convergents occur every other step. Lemma~\ref{input} applied twice gives $q=n^{1/2+o(1)}$, while $T_1(q)\ge n$ implies $H_*(n)<q$.
\end{proof}

\section{A family in which the correction is essential}\label{counter}
We vary the growth rate of the target while keeping the ranks $W_t$ unchanged. For $2/5<c'<11/25$, use
\[
 M'_r=\left\lfloor 3^{c'(r+1)}/\sqrt5\right\rfloor,\qquad
 \ell'_r=\min\{t\ge1:W_t\ge M'_r\}.
\]
Use primes for the statistics defined by $c',\ell'_r$, with the same lower index 50. Throughout this section the parameters in formulas involving the slope are evaluated at $c'$ and $\nu'=c'\lambda$. The Binet error is replaced by a uniform exponentially small rounding error.

\begin{theorem}\label{examples}
In every open subinterval of $(2/5,11/25)$ there is an irrational $c'$ and a sequence of primitive lengths $q\to\infty$ such that $C'_q\gg q^2$. Along this sequence
\[
 P'_q+\beta q\log(1-\exp(-\delta'/\beta))\gg q^2.
\]
\end{theorem}
\begin{proof}
Start inside a nonempty interval with closure contained in the prescribed interval. Take a sufficiently large prime $q$ and an integer $a$ with $3\nmid a$ and $\alpha=a/q$ in its middle third. As $X$ varies from $q^6$ to $2q^6$, put $c'=\alpha(1-\beta/X)$. These slopes stay in the interval and $a=\lceil qc'\rceil$. Formula \eqref{z} gives
\[
 q z_0=a+\frac{a}{2c'\lambda}\log\frac{X}{5\e K^2}.
\]
This continuous function changes by a quantity of order $q$ between the endpoints, since $c'=\alpha+O(q^{-6})$. It attains an integer $m$ at an interior point. On a smaller nondegenerate closed interval of slopes we therefore have
$|X(\nu'/\alpha)(z_0-m/q)|<1/100$. In particular $\delta'=\beta a/X\ll q^{-5}$ and $q|z_0-m/q|=O(q/X)=o(1)$, so these are the parameters selected by the small-$\delta$ convention.
Iterate inside successive interiors with $q$ increasing. The nested intervals give a slope having all these properties. It is irrational because it has infinitely many distinct reduced approximants with positive errors $O(q^{-6})$.

For each selected $q$ consider the integers $t=\alpha r+m/q$ satisfying
\[
 X+\tfrac54\sqrt X\le t\le X+\tfrac32\sqrt X,\qquad
 t+a\equiv2\pmod3 .
\]
They form a grid of step $3a$ in this interval, since $a$ is coprime to $q$ and $3\nmid a$. There are $\gg\sqrt X/a\gg q^2$ of them. They give $r>R'$ because $\alpha R'=X+O(q)$ and $m/q=O(\log X)$. At these points and at their translates by $a=o(\sqrt X)$, put $w=(t-X)/\sqrt X$. From \eqref{identity} and \eqref{rank},
\[
 X(\log W_t-\log M'_r)=w^2/4-X\theta-b'_{t\bmod3}+o(1).
\]
The corresponding translated expression replaces $w$ by $w+o(1)$. Now $25/64\le w^2/4\le9/16$. The first expression is strictly positive since $t\not\equiv2$, and the second is strictly negative. Both phases differ from the indicated ranks by $o(1)$, so $D'_{r,q}=1$. This proves the lower bound for $C'_q$ without any Diophantine estimate on the constructed slope. Finally the telescoping in \eqref{signed} holds with $O(q)$ error simply by bounding the ceiling errors by one, and \eqref{anomaly} gives the second assertion.
\end{proof}

The theorem distinguishes the possible size of the periodic correction from the separate arithmetic question for $\log_3\ph$. The constructed targets have a different growth rate and do not assert any additional property of the original logical delay.

\section{Finite checks and scope}
We record finite checks to indicate the scale of the effect. All preceding arguments are analytic. For the original threshold we tested every $1\le L\le10000$. For each length we took a rational lower bound $\delta_-$ on $\delta$ and used
\[
 n_L=\max\left(1000,\left\lfloor\frac{11L/20+40}{\delta_-}\right\rfloor+1\right).
\]
By \eqref{cap} and $R\le\beta L/\delta$, this covers both sums in \eqref{anomaly} by scanning $50\le r<n_L$. We computed thresholds through $\max_{L\le10000}(n_L+L)=29\,166\,017$. We enclosed Fibonacci numbers by directed dyadic recurrence and updated $\binom{t}{b_t}$ by multiplying by $t/b_t$ or $t/(t-b_t)$ according as the rank increased or remained fixed. At each selected $t$ we certified
$2^{b_{t-1}}\binom{t-1}{b_{t-1}}<F_{r+1}<W_t$.
These strict integer comparisons imply \eqref{threshold}. Direct integer evaluation independently checked the thresholds through $r=5000$. The sign of $\log(1+L/r)-2(p\lambda-L\nu)$ determined $\lfloor R\rfloor$ with rational enclosures.

\begin{center}
\begin{tabular}{rrrrr}
\toprule
$p\bmod3$ & Lengths & $C_L=0$ & $C_L=1$ & $C_L\ge2$\\
\midrule
0&3334&3314&20&0\\
1&3334&3316&18&0\\
2&3332&3303&29&0\\
\bottomrule
\end{tabular}
\end{center}
All 67 units came from $D=-1$ before $R$. For example at $L=9$, $p=4$, $\lfloor R\rfloor=66$ and the deficit is at $r=63$. At $L=6034$ the values are $\lfloor R\rfloor=23\,839\,215$, $T_1=23\,576\,754$, $N_1=22\,361$ and $C_L=0$.

Separately, a 4096-bit rational enclosure for $c$ gave a common continued-fraction prefix through $q\le10^{500}$, with the next denominator above the bound. There were 990 convergents including $0/1$, of which 494 were upper convergents with $q\ge3$. Direct interval comparisons gave $(a-qc)q^3>1$ for each of the latter. Legendre's criterion thus excludes every reduced $0<a/q-c\le q^{-4}$ in $3\le q\le10^{500}$. The check concerns a finite range and the constant one. The uniform asymptotic laws follow from Lemma~\ref{input} and the preceding proofs. The finite check does not decide the boundedness criterion in Proposition~\ref{criterion}.


\begin{thebibliography}{11}
\raggedright
\bibitem{Berthe} V. Berth\'e, Fr\'equences des facteurs des suites sturmiennes,
\emph{Theoret. Comput. Sci.} \textbf{165} (1996), 295--309.
\href{https://doi.org/10.1016/0304-3975(95)00224-3}{doi:10.1016/0304-3975(95)00224-3}.
\bibitem{Ch} G. V. Chudnovsky, Irrationality exponents of logarithmic numbers: Values, quotients, and graded approximation, preprint (2026).
\href{https://arxiv.org/abs/2610.28079v1}{arXiv:2610.28079v1}.
\bibitem{KM} J. Konieczny and C. M\"ullner, Bracket words along Hardy field sequences,
\emph{Ergodic Theory Dynam. Systems} \textbf{44} (2024), 2621--2648.
\href{https://doi.org/10.1017/etds.2023.112}{doi:10.1017/etds.2023.112}.
\bibitem{Lothaire} M. Lothaire, \emph{Algebraic Combinatorics on Words}, Encyclopedia of Mathematics and its Applications 90, Cambridge University Press, 2002.
\bibitem{Oh} Y. Ohkubo, Notes on Erd\H{o}s--Tur\'an inequality, \emph{J. Austral. Math. Soc. Ser. A} \textbf{67} (1999), 51--57.
\href{https://doi.org/10.1017/S1446788700000860}{doi:10.1017/S1446788700000860}.
\bibitem{OAI} OpenAI, \emph{Approximation and subspace theorems for curve periods}, Lean source (2026), \texttt{CurvePeriods.ApproximationAndSubspace}, definitions \texttt{iteratedIntegral}, \texttt{curvePeriodField}, theorem \texttt{irrationality\_exponent}.
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/Transcendence/CurvePeriods/ApproximationAndSubspace.lean}{openai/math, revision \texttt{0a7d702ba75d}}.
\bibitem{P} L. Pezzullo, The exact maximum finite delay of one-axis substitution coverage in K3 and LP, Hexagon preprint (2026).
\href{https://hexagonmath.org/2612.13188v1}{hexagon:2612.13188v1}.
\bibitem{Robbins} H. Robbins, A remark on Stirling's formula, \emph{Amer. Math. Monthly} \textbf{62} (1955), 26--29.
\href{https://doi.org/10.2307/2308012}{doi:10.2307/2308012}.
\bibitem{Suth} A. V. Sutherland, \emph{Verification files for Lean proofs of Leopoldt's conjecture and related results}, section \texttt{CurvePeriodApproximation}, December 2026.
\href{https://math.mit.edu/\string~drew/leopoldt/}{MIT verification archive}.
\bibitem{TT} R. F. Tichy and G. Turnwald, Logarithmic uniform distribution of $(\alpha n+\beta\log n)$, \emph{Tsukuba J. Math.} \textbf{10} (1986), 351--366.
\href{https://doi.org/10.21099/tkbjm/1496160463}{doi:10.21099/tkbjm/1496160463}.
\bibitem{Yesha} N. Yesha, The pair correlation of $\alpha n+\beta\log n$ modulo one, preprint (2026).
\href{https://arxiv.org/abs/2611.32367}{arXiv:2611.32367}.
\end{thebibliography}
\end{document}